\documentclass[11pt,letterpaper]{article}
\usepackage[width=6.65in,top=0.88in,bottom=0.88in,headheight=15pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,booktabs,array,caption,enumitem,fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18384E}
\definecolor{link}{HTML}{125F78}
\usepackage[colorlinks,allcolors=link,pdfauthor={Jouni Helminen},
  pdftitle={Surface-code decoding under crosstalk and drift}]{hyperref}
\usepackage{xurl}
\usepackage{tikz}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{13pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt}{3pt}
\setlist{nosep,leftmargin=1.4em}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newenvironment{tabblock}[2]{\par\medskip\noindent\begin{minipage}{\linewidth}
  \centering\captionof{table}{#2}\label{#1}\small}{\end{minipage}\par\medskip}
\newcommand{\plot}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}
  \centering\includegraphics[width=\linewidth]{#1}\captionof{figure}{#3}\label{#2}
  \end{minipage}\par\medskip}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace}{\par}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Surface-code decoding under crosstalk and drift\par}
\smallskip
{\large Neural priors across scales, syndrome calibration and fault discovery\par}
\medskip
Jouni Helminen \quad\textperiodcentered\quad Independent Research \quad\textperiodcentered\quad
\href{mailto:jouni@helminen.co}{\texttt{jouni@helminen.co}}\\[3pt]
{\small January 4, 2027}
\end{center}

\begin{abstract}
A surface-code decoder can fail because fault rates have changed, because its model omits a fault, or because inference loses information even with the correct model. We separate these effects in simulated rotated memories. A neural prior trained at distances three and five, combined with belief propagation and matching, reduced logical failures relative to correlated PyMatching v2.4.0 on all seven biased-crosstalk geometries, five of them unseen. On square extrapolations, the ratios of baseline to first-model failures ranged from $1.43\times$ to $1.77\times$, and a three-model vote reached $1.84\times$ at distance eleven. A 20-literal \texttt{SHUNT} filter implemented with \texttt{lop3.b32} made no wrong accepts in $24{,}000$ depolarizing trials, although short crosstalk codes retained collisions.

In separate drift experiments, fixed-support composite pseudolikelihood (PL) fit detector hyperedge rates without logical labels in $12$--$127$\,ms. With $50{,}000$ calibration shots, correlated matching made $11.4\%$ fewer errors on hotspots and aligned switches, closing $93\%$ of the observed gap to matching with the true model. PL improved on static correlated matching in $35/36$ hotspot and switch cells under per-run Holm adjustment and $32/36$ under a joint 90-test adjustment. Guarded Walsh--M\"obius screening recovered uniform spectator supports at $99.72\%$ precision and $65.29\%$ recall. It preserved every hotspot prediction but yielded no Holm-significant improvement over fixed PL in $90$ comparisons. Even matching with the true model failed more often in aggregate than fixed PL under uniform spectator noise.
\end{abstract}

\section{Introduction}
A rotated surface code of distance $d$ monitors $d^2$ data qubits for $T$ rounds. A detector records a change relative to an expected parity. The decoder must infer the logical effect of the faults from these changes. A detector error model (DEM) specifies possible faults, the detector sets they toggle (their \emph{supports}), their logical flips (their \emph{frames}) and their probabilities. One physical event can toggle several detectors. Decomposing such a hyperedge into graph edges makes minimum-weight perfect matching (MWPM) efficient~\cite{higgott2023sparse}, but the components can share a cause.

We ask three questions. Can a predictor trained on small codes use the particular syndrome of a larger code to refine a matching graph? Can an unlabeled stream recover drifting rates on a known graph? When the graph lacks a fault entirely, does finding it improve the logical decision? The first question concerns inference on one shot. The others concern estimation across shots. Conflating them obscures which information the decoder can use.

Neural and belief-assisted decoding~\cite{bausch2024learning,higgott2023belief} motivate the first experiment. We extend a size correction for attention~\cite{chai2027go} to space and time and measure the cost of filtering sparse shots before neural inference. For the other questions we build on adaptive pair estimators~\cite{spitz}, syndrome-based DEM estimation~\cite{blume,arms} and work on augmenting correlated matching graphs~\cite{augmentation}. We hold out logical outcomes during adaptation and compare learned models with the hidden simulator model on identical shots.

\lead{Scope}
All results are simulations. The design compares methods within each circuit family. The neural transfer study uses a biased controlled-NOT schedule, whereas the drift study uses a controlled-$Z$ schedule with independently injected faults. Their results do not estimate the gain from combining the methods. Appendix~\ref{sec:synthetic} reports the simpler two-observable controls.

\clearpage
\section{A neural prior across space and time}\label{sec:stim}
For a rotated $Z$ memory, one shot supplies $T(d^2-1)$ detector bits and one logical outcome. We predict local fault probabilities and leave the global parity constraint to matching. This choice matters. In the synthetic two-observable experiment, predicting both logical bits directly from global tokens gave $6.19\%$ error at $d=5$ and $50.25\%$ at $d=17$. With local fault predictions and a matching stage, the latter rate was $0.800\%$ without target training.

\subsection{What attention stretching preserves}
Consider one query in one attention head. A larger lattice adds interior keys faster than boundary keys. We pool the reference interior positional parameters and reuse them on the larger grid. A multiplicity correction compensates for the extra copies.

\begin{theorem}[Conditional invariance of class mass]\label{thm:mass}
Partition the allowed keys at two sizes into corresponding nonempty classes $c,c'$ of sizes $n_c,n'_c$. Write $s_i,s'_i$ for the uncorrected logits, including positional terms. Suppose there is a common $\kappa>0$ such that, for every class,
\[
   \frac{1}{n'_c}\sum_{i\in c'}e^{s'_i}
      =\frac{\kappa}{n_c}\sum_{i\in c}e^{s_i}.
\]
Adding $-\log(n'_c/n_c)$ to each logit in $c'$ preserves the softmax mass of every class.
\end{theorem}
\begin{proof}
The corrected total weight of $c'$ is $(n_c/n'_c)\sum_{i\in c'}e^{s'_i}=\kappa\sum_{i\in c}e^{s_i}$. The same factor multiplies the normalization, so division gives the reference class mass.
\end{proof}

\noindent Matching mean logits alone is insufficient. With one boundary logit zero, replacing bulk logits $(0,0)$ by $(1,-1,1,-1)$ changes corrected boundary mass from $1/3$ to $1/(1+2\cosh 1)$. The hypothesis concerns each softmax separately. Spatial outputs affect temporal queries, and trained keys need not satisfy it.

On a grid of side $d+1$ with a two-cell rim, the interior has side $d-3$. Relative to $d_0=5$, the multiplicities of corner, side and interior classes scale as $1,r,r^2$ with $r=(d-3)/(d_0-3)$. We apply the corresponding negative log factors for $d>5$. The temporal interior on a grid of $T+1$ slices with one border slice at either end scales by $(T-1)/(T_0-1)$ for $T_0=5$. The synthetic $T$-slice version uses $(T-2)/(T_0-2)$.

\subsection{From local logits to a matching problem}
A $404{,}936$-parameter transformer with four axial blocks, width $64$ and four heads predicts a residual for each mechanism $m$. Its logit is the DEM prior log odds plus a learned multiple of the correction from three Tanner-graph belief propagation (BP) iterations and the neural residual. Denote its sigmoid by $p_m$. For a projected $Z$ edge $g$, group contributions by frame $b\in\{0,1\}$ and compute
\[
 p_{g,b}=\tfrac12\Bigl(1-\prod_{m\in\mathcal M_{g,b}}(1-2p_m)\Bigr),\qquad
 p_g=p_{g,0}+p_{g,1}-2p_{g,0}p_{g,1},\qquad
 w_g=\log\frac{1-p_g}{p_g}.
\]
This XOR rule assumes independent contributions after conditioning, an approximation. We assign the dominant frame $\mathbf 1[p_{g,1}>p_{g,0}]$. For $w_g<0$ we toggle the endpoints and frame, then solve with $|w_g|$. Indeed, substituting $x_g=1-y_g$ changes $w_g x_g$ to $w_g+|w_g|y_g$ and shifts the parity constraint by the edge boundary. This Nishimori gauge change is exact for the supplied weights. Our C++17 weighted Blossom implementation with one boundary had $0/10{,}000$ disagreements with static PyMatching across five square geometries ($2{,}000$ each, odd $d=3$ through $11$). This checks the graph solver. The most likely logical class may contain many different fault configurations.

\clearpage
\subsection{Circuit design and separation of training from evaluation}
We use Stim~1.16.0~\cite{gidney2021stim} and PyMatching~v2.4.0 throughout. Both neural benchmarks use four controlled-NOT (CX) layers per round. Ordinary matching (PM) and two-pass correlated matching (CorrPM) use the channel-specific decomposed DEM. CorrPM enables correlations at graph construction and decoding. The stretched decoder knows the target circuit and its DEM but uses no target training or validation shots.

\lead{Equal-rate depolarization}
Stim applies Clifford depolarization, reset flips, pre-measurement flips and pre-round data depolarization with the same parameter $p=0.005$. The label SI1000 in Figure~\ref{fig:stim} denotes this equal-rate control. The drift experiments in Section~\ref{sec:design} use a separate gate-dependent SI1000 schedule~\cite{si1000}.

\lead{Biased crosstalk}
The second channel uses $p=0.0045$, a $6{:}3{:}1$ idle $Z{:}Y{:}X$ bias, $Z/Y$-biased two-qubit noise after CX, and additional two-qubit Pauli faults on disjoint pairs of active neighboring data qubits. The spectator budget is $0.40p$ per selected pair. Reset and pre-measurement flip rates are $0.5p$ and $0.8p$. We sample the physical circuit for evaluation. DEM extraction allows the independent approximation of disjoint Pauli alternatives. The calibrated baseline knows the channel specification but still uses a graph approximation.

\lead{Training}
Separate models for each channel use $32{,}000$ DEM samples at each of $(3,3)$ and $(5,5)$, with equal weights on mechanism and edge-bucket binary cross-entropies. Training took $450$ updates of batch size $128$ per seed ($2549$, $2550$, $2551$). On $6{,}000$ held-out $(5,5)$ shots we chose learning rate $0.002$ over $0.0035$ for both channels. The BP-only comparator used the best coefficient among $0.45,0.65,0.85$, respectively $0.65$ and $0.85$ for the two channels. Neither training nor selection used $d>5$ or $T>5$. Each model saw the same evaluation shots within a channel and geometry.

\plot{fig3_stim_circuit_dem_and_e2e_latency.pdf}{fig:stim}{\textbf{Circuit transfer, training cost and latency.}
(a) Logical error on square crosstalk circuits. Stars mark training sizes. Bars give $95\%$ Wilson intervals for the matching baselines and majority vote.
(b) Mean and sample standard deviation across three training seeds at $(9,9)$. The annotated paired test uses the first models only.
(c) T4 kernel timings and host-to-host latency per shot on the equal-rate control at $p=0.001$. Whiskers extend from the median to the 99th percentile.}

\lead{Matched compute}
On an NVIDIA Tesla T4, small-code pretraining took $41.9$\,s for depolarization and $44.9$\,s for crosstalk. The corresponding budgets of $2.452\times10^{13}$ and $2.577\times10^{13}$ FLOPs purchased $101$ and $99$ native $(9,9)$ updates of batch size $64$. At $(9,9)$ under crosstalk, zero-shot training gave $0.497\%\pm 0.028\%$ versus $0.563\%\pm 0.033\%$ for the matched native fit. Among $20{,}000$ trials, $28$ failed only for the first native model and $11$ only for the first stretched model ($p=0.00948$). Doubling native compute gave $0.503\%\pm0.008\%$ ($p=0.185$). Another half budget of target training on the stretched models gave $0.488\%\pm0.003\%$.

\clearpage
\subsection{What transfers to larger codes?}\label{sec:neuralresults}
Table~\ref{tab:stim_dem} separates the first trained model from the vote. The comparison with BP alone measures how much of the improvement survives removal of the neural residual. A separately trained model without BP tests the learned prior alone. Both ablations retain the same final matching step.

\begin{tabblock}{tab:stim_dem}{\textbf{Logical failures on independent circuit shots.}
Stars denote training geometries. $n$ is in thousands. BP uses three iterations without a network, NN disables BP, and the first model and majority vote combine both. Brackets give $95\%$ Wilson intervals in percent. The last columns compare the first model to CorrPM, with first-only and CorrPM-only failures and unadjusted two-sided exact McNemar $p$.}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrcrrrccr@{}}
\toprule
$(d,T)$ & $n$ & PM & CorrPM [CI] & BP & NN & First & Vote [CI] & Discordant & $p$\\
\midrule
\multicolumn{10}{@{}l}{\emph{Equal-rate depolarization, $p=0.005$}}\\
$(3,3)^*$ & 16 & 297 & 285 [1.59, 2.00] & 296 & 296 & 285 & 274 [1.52, 1.93] & 39/39 & 1.000\\
$(5,5)^*$ & 16 & 211 & 181 [0.98, 1.31] & 164 & 189 & 162 & 163 [0.87, 1.19] & 52/71 & 0.104\\
$(7,7)$ & 16 & 154 & 93 [0.47, 0.71] & 93 & 123 & 95 & 94 [0.48, 0.72] & 39/37 & 0.909\\
$(9,9)$ & 20 & 148 & 74 [0.29, 0.46] & 72 & 87 & 62 & 64 [0.25, 0.41] & 23/35 & 0.148\\
$(11,11)$ & 12 & 49 & 11 [0.05, 0.16] & 12 & 23 & 11 & 9 [0.04, 0.14] & 8/8 & 1.000\\
$(5,15)$ & 16 & 687 & 457 [2.61, 3.13] & 465 & 500 & 431 & 437 [2.49, 3.00] & 149/175 & 0.165\\
$(5,25)$ & 12 & 819 & 594 [4.58, 5.35] & 592 & 684 & 592 & 585 [4.50, 5.27] & 219/221 & 0.962\\
\midrule
\multicolumn{10}{@{}l}{\emph{Biased crosstalk, $p=0.0045$}}\\
$(3,3)^*$ & 16 & 1,211 & 1,284 [7.61, 8.46] & 297 & 330 & 283 & 281 [1.56, 1.97] & 122/1123 & $<10^{-16}$\\
$(5,5)^*$ & 16 & 376 & 261 [1.45, 1.84] & 197 & 244 & 196 & 194 [1.05, 1.39] & 74/139 & $9.98\times10^{-6}$\\
$(7,7)$ & 16 & 331 & 192 [1.04, 1.38] & 134 & 182 & 134 & 136 [0.72, 1.00] & 51/109 & $5.27\times10^{-6}$\\
$(9,9)$ & 20 & 329 & 145 [0.62, 0.85] & 104 & 157 & 94 & 95 [0.39, 0.58] & 49/100 & $3.57\times10^{-5}$\\
$(11,11)$ & 12 & 132 & 46 [0.29, 0.51] & 24 & 41 & 26 & 25 [0.14, 0.31] & 16/36 & 0.00779\\
$(5,15)$ & 16 & 1,240 & 744 [4.33, 4.99] & 579 & 706 & 557 & 551 [3.17, 3.74] & 217/404 & $<10^{-13}$\\
$(5,25)$ & 12 & 1,399 & 882 [6.90, 7.83] & 653 & 814 & 631 & 613 [4.73, 5.52] & 245/496 & $<10^{-16}$\\
\bottomrule
\end{tabular*}
\end{tabblock}

\lead{Geometry and channel}
Under crosstalk, both the first model and the vote reduced failures relative to CorrPM on $7/7$ geometries. Only the five unstarred rows are zero-shot. At $d=T=7,9,11$, the ratios of CorrPM failures to first-model failures were $1.43\times$, $1.54\times$ and $1.77\times$. For the vote they were $1.41\times$, $1.53\times$ and $1.84\times$. At $(11,11)$ the vote failed alone on $14$ shots and CorrPM alone on $35$ ($p=0.00380$). On the longer $(5,15)$ and $(5,25)$ memories the ratios using mean error across seeds were $1.32\times$ and $1.41\times$. The depolarizing control showed no significant advantage over CorrPM. At $(11,11)$ the vote made nine errors and CorrPM eleven, too few to establish equivalence.

\lead{Attribution}
The three-seed crosstalk error rates (mean and sample standard deviation) were $1.763\pm 0.017\%$ at $(3,3)$, $0.497\pm 0.028\%$ at $(9,9)$ and $0.217\pm 0.017\%$ at $(11,11)$. BP alone explains much of the gain and even gave the lowest count at $(11,11)$. Adding the neural residual reduced first-model failures from $104$ to $94$ at $(9,9)$ and from $579$ to $557$ at $(5,15)$. On the depolarizing $(5,15)$ control the corresponding change was $465$ to $431$ ($p=0.0213$). The neural-only variant improved on CorrPM in six crosstalk rows, with $(9,9)$ the exception.

\lead{Attention and error}
On matched slices of $8{,}000$ shots the last-block spatial boundary mass at $d=11$ changed from $0.4712$ to $0.8269$ under multiplicity correction on depolarization and from $0.4396$ to $0.7822$ on crosstalk. Yet at $(11,11)$, full correction, no correction, spatial correction, trilinear interpolation and local $5^3$ attention gave $7,7,7,6,9$ depolarizing failures and $16,16,16,17,15$ crosstalk failures. Preserving attention mass does not by itself explain the error reduction.

\clearpage
\section{Filtering sparse shots before neural inference}\label{sec:filter}
For a candidate edge $f$ on the $Z$ graph, let $P_f$ contain its one or two detector endpoints and let $N_f$ be an exclusion set disjoint from $P_f$. A clause fires when
\[
 C_f(s)=\Bigl(\bigwedge_{u\in P_f}s_u\Bigr)\wedge
        \Bigl(\bigwedge_{v\in N_f}\neg s_v\Bigr).
\]
We deduplicate footprints, discard edges whose minority frame probability exceeds $1\%$ of the majority probability and connect every pair of $Z$ detectors sharing a raw DEM fault. Each clause excludes its full open neighborhood. For a mechanism with the same $Z$ footprint but the opposite frame and a nonempty $X$ footprint, we also veto an associated $X$ detector. Clauses exceeding the 20-literal budget are omitted.

\begin{lemma}[Coverage]\label{lem:coverage}
Suppose every two-site footprint is an edge in the exclusion graph and all open neighborhoods are excluded. If $S_+$ is the active $Z$ support, the firing clauses cover $S_+$ exactly when $\sum_{f:C_f=1}|P_f|=|S_+|$.
\end{lemma}
\begin{proof}
Every firing footprint lies in $S_+$. If distinct footprints intersect, one contains an endpoint outside the other adjacent to a shared endpoint. That active endpoint violates the other's exclusion clause. Firing footprints are therefore disjoint, so their cardinalities add.
\end{proof}

\noindent Coverage determines a representative with zero residual $Z$ syndrome. It cannot certify the logical frame. At $d=5$, complementary $X$ strings on a logical row can have the same nonempty syndrome and opposite logical labels. Our bit-sliced PTX \texttt{lop3.b32} implementation evaluates up to $32$ clauses in parallel per lane. The \texttt{SHUNT} gate (immediate \texttt{0x08}) implements $a\land b\land\neg c$, with $16$ leaves and four additional veto inputs per tree. Four counters distinguish footprint size and frame. Shots failing the coverage test go to the full decoder.

\begin{tabblock}{tab:filter}{\textbf{Hyperedge closure with the opposite-frame veto.} The denominators are all input shots at each rate, including rejected shots. Each entry gives the percentage accepted and the number of wrong accepts. The plan size is for $p=0.001$.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Channel & $d=T$ & Shots per rate & Plan (KiB) & $p=0.001$ & $p=0.003$\\
\midrule
Depolarizing & 5 & 4,000 & 16.63 & $96.80\%$, 0 & $80.55\%$, 0\\
 & 7 & 4,000 & 100.21 & $90.45\%$, 0 & $48.65\%$, 0\\
 & 9 & 4,000 & 277.13 & $78.60\%$, 0 & $18.32\%$, 0\\
\addlinespace
Crosstalk & 5 & 2,000 & 20.05 & $94.05\%$, 2 & $76.25\%$, 6\\
 & 7 & 2,000 & 70.68 & $63.85\%$, 0 & $22.00\%$, 0\\
 & 9 & 2,000 & 153.47 & $25.10\%$, 0 & $1.55\%$, 0\\
\bottomrule
\end{tabular*}
\end{tabblock}

\noindent The closed filter recorded $0/24{,}000$ wrong accepts in the depolarizing replay and $0/8{,}000$ at $d=7,9$ under crosstalk. At $d=5$ under crosstalk, replacing nearest-neighbor exclusion reduced wrong accepts from $48$ to $2$ at $p=0.001$ and from $118$ to $6$ at $p=0.003$. The remaining errors rule out unconditional acceptance guarantees.

\lead{Latency}
The original T4 timing stream preceded the final closure replay. The raw kernel took $4.82$--$10.86\,\mu$s for one shot and $0.072$--$0.543\,\mu$s per shot in batches of $64$. Including packing and PCIe transfers, accepted single shots took $265.9$--$447.7\,\mu$s at the median on depolarizing circuits. Neural escalation raised the hybrid 99th percentile to $20.1$--$57.4$\,ms. At $p=0.001$, CPU CorrPM medians were $7.47$, $18.98$ and $20.36\,\mu$s for $d=5,7,9$. The filter avoids neural calls, but the discrete GPU implementation did not improve host latency over CPU matching. Appendix~\ref{sec:timing} gives the distributions.

\clearpage
\section{Syndrome-only calibration of detector hyperedges}\label{sec:pl}
The network can change an edge weight for a particular shot. Calibration estimates a distribution from many shots. Here the learner receives only a nominal circuit and an $N$-row Boolean matrix of its $Z$ and $X$ detectors. It receives no logical outcomes, active coupler list, change flag, physical rates or hidden DEM. We first keep the nominal supports fixed. Section~\ref{sec:screen} asks when the observations justify adding new ones.

\subsection{Local conditionals of a common parity model}
Cancel repeated indices modulo two, including across graph decomposition separators. Combine independent mechanisms having the same nonempty detector support $F$. Let $p_F<1/2$ denote their odd probability, $q_F=-\tfrac12\log(1-2p_F)$ their additive intensity, and $s$ the XOR of the active supports. For $A$ a set of detectors write $\chi_A(s)=(-1)^{\sum_{i\in A}s_i}$. Independence gives
\begin{equation}\label{eq:moment}
 m_A=\mathbb E\chi_A(s)
 =\prod_{F:\,|A\cap F|\ {\rm odd}}(1-2p_F)
 =\exp\Bigl(-2\sum_{F:\,|A\cap F|\ {\rm odd}}q_F\Bigr),\qquad m_\varnothing=1.
\end{equation}
For each nominal support $S$ of size one through four, Walsh inversion gives its exact local marginal and the full conditional \emph{within that marginal},
\[
 P_S(x)=2^{-|S|}\sum_{A\subseteq S}\chi_A(x)m_A,\qquad
 C_{Si}(x)=\frac{P_S(x)}{P_S(x)+P_S(x\oplus e_i)},\quad i\in S.
\]
Here $e_i$ flips bit $i$. Faults extending outside $S$ still enter through~\eqref{eq:moment}. The conditional uses the other bits of $S$ only. In particular, its logit is not the physical log odds of a fault.

\lead{Regularized composite pseudolikelihood}
Following the single-site comparison used in CRAM~\cite{cram}, we score an observed bit against its alternative. The variables here are detectors and the parameters govern independent faults. Write $\widehat f_S$ for empirical pattern frequencies, $P_S^0$ for the nominal marginal and $\mathcal F_0$ for the nominal support family. Set
\[
 \widetilde f_S=\frac{N\widehat f_S+2000P_S^0}{N+2000},\qquad
 q_F=r_{g(F)}q_F^0,\qquad
 p_F=\tfrac12(1-e^{-2q_F}).
\]
Time translates share a multiplier when spatial coordinates, relative times and nominal intensity (rounded to 12 decimal places) agree. Starting at $r_g=1$, we take at most $18$ L-BFGS-B iterations with $0.05\le r_g\le32$ to minimize
\begin{equation}\label{eq:pl}
 \mathcal L(r)=-\sum_{S\in\mathcal F_0}\sum_{i\in S}\sum_{x\in\{0,1\}^S}
 \widetilde f_S(x)\log C_{Si}(x)
 +\frac{12}{N+2000}\sum_g(r_g-1-\log r_g).
\end{equation}
The penalty has its minimum at the nominal rates. Packed parity counts and sparse subset transforms let the optimizer reuse local tables of at most $16$ entries. The fit differentiates neither through a decoder nor through time. Overlapping terms are dependent, so we do not use the Hessian as a sampling covariance or assume a global optimum.

\subsection{Using the same fit in two decoders}
CorrPM retains the nominal relative intensity split among mechanisms with indistinguishable supports and rebuilds the graph. An alternative uses one damped Tanner sweep before the signed-weight reduction in Section~\ref{sec:stim}. For $i\in F$ the cavity product is $u_{iF}=m_{\{i\}}/(1-2p_F)$. Add $0.75\cdot0.65\sum_{i\in F}(2s_i-1)\,2\operatorname{atanh}u_{iF}$ to the prior logit, then project onto $Z$ edges and match. This single-sweep variant is distinct from the three-iteration neural experiment. Neither method can infer a logical-only fault or the frame split of identical detector signatures from syndromes alone.

\clearpage
\subsection{Hidden drift and paired evaluation}\label{sec:design}
For $T=d\in\{5,7,9\}$, replace CX by H--CZ--H on the target, cancel adjacent Hadamards and separate measurement and reset. With $p=0.003$, use CZ depolarization $p$, Hadamard and idle depolarization $p/10$, reset flips $2p$, pre-measurement flips $5p$ and additional idle depolarization $2p$ during reset and measurement~\cite{si1000}. The resulting nominal models contain $1{,}677$, $5{,}471$ and $12{,}705$ supports with $725$, $1{,}563$ and $2{,}717$ multipliers. The simulator adds one of the following changes without informing the learner.

\begin{description}[leftmargin=1.55em,labelwidth=1em,itemsep=2pt,topsep=4pt]
\item[S] Uniform spectator coverage. Data qubits receive extra $Z$ flips at $0.6p$ after each CZ layer. Each horizontal or vertical neighboring data pair receives independent $ZZ$ and $YY$ bursts at ancilla readout, with probabilities $60\%$ and $40\%$ of a pair budget ranging from $3$ to $6$ times $0.08p$.
\item[H] Local hotspot. CZs touching a patch of Chebyshev radius two about $(d-1,d+1)$ in Stim coordinates have six to ten times the nominal depolarization.
\item[J] A switch from S to a hotspot centered at $(d+1,d-1)$.
\item[P] Sparse spectator coverage. Retain the $Z$ bias of S and restrict pair bursts to the central $3\times3$ data patch.
\item[R] A reverse switch from H to S.
\end{description}

\noindent Two runs use seed bases $25581000$ and $25582000$. Add $100d+10i$ for zero-based index $i$ in S, H, J, P, R order. Add one to that case seed for the pre-switch stream and two for testing. The static regimes use nested prefixes of $N\in\{2000,10000,50000\}$ shots. For J and R, three clocks refit on nonoverlapping windows of their respective widths from stream origin. A jump after $50{,}000$ shots aligns with all clocks. We score the first complete post-jump fit at each width. This favorable alignment tests recovery after $N$ new observations. It leaves detection delay and mixed windows untested.

We freeze fits before drawing the $16{,}000$ independent test shots per run, case and distance. All widths and decoders share these shots. Thus $90$ cells contain $480{,}000$ distinct test shots. The expanded experiment reuses the original S, H and J observations. The oracle receives the exact hidden DEM, with independent faults and no approximate disjoint conversion. Its decoder remains approximate.

\begin{tabblock}{tab:drift}{\textbf{Held-out failures by calibration size.}
H and J together cover $192{,}000$ shots per row, S covers $96{,}000$. Static and oracle columns use CorrPM. The pair estimate uses the $Z$ projection~\cite{spitz}. PL supplies identical rates to one-sweep BP with Blossom and to CorrPM. Rows at different $N$ reuse shots and cannot be summed.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Case & $N$ & Static & Pair estimate & PL + BP & PL + CorrPM & Oracle\\
\midrule
H + J & 2,000 & 16,210 & 19,248 & 16,442 & 14,937 & 14,216\\
H + J & 10,000 & 16,210 & 18,394 & 15,956 & 14,536 & 14,216\\
H + J & 50,000 & 16,210 & 18,263 & 15,851 & 14,356 & 14,216\\
\addlinespace
S & 2,000 & 4,433 & 5,369 & 4,757 & 4,339 & 4,402\\
S & 10,000 & 4,433 & 5,372 & 4,800 & 4,358 & 4,402\\
S & 50,000 & 4,433 & 5,299 & 4,777 & 4,329 & 4,402\\
\bottomrule
\end{tabular*}
\end{tabblock}

\noindent At $N=50{,}000$, fixed PL plus CorrPM saved $1{,}854$ failures on H and J, an $11.4\%$ reduction. The descriptive fraction of the static-to-oracle gap closed is
\[
  \frac{16{,}210-14{,}356}{16{,}210-14{,}216}\simeq 0.9298\ \simeq 93\%.
\]
This quantity has no interpretation as a fraction of optimal performance. On S even the direction of the comparison with the oracle changes.

\clearpage
\subsection{Uncertainty, multiplicity and time to refresh}\label{sec:holm}
Within a test cell, let $a$ and $c$ count failures exclusive to the fitted and static decoders, respectively. The exact two-sided McNemar probability is
\[
 p_{\rm pair}=\min\left\{1,\ 2^{1-a-c}\sum_{j=0}^{\min(a,c)}\binom{a+c}{j}\right\}.
\]
For a family of $m$ tests ordered by increasing $p$, Holm adjustment gives $\min\{1,\max_{j\le i}(m-j+1)p_{(j)}\}$ at rank $i$. We use familywise level $0.05$. A lower count alone does not constitute a significant improvement. Wilson intervals describe conditional test uncertainty and omit variation from fitting new streams or changing devices.

\lead{Original analysis}
The primary test compared one-sweep PL--BP against ordinary matching, static CorrPM, the pair estimator and oracle CorrPM, giving $108$ tests per run. Against static CorrPM, PL--BP had $2$ significant wins and $4$ losses in the first run, then $4$ wins and $9$ losses in the repeat. It lost at distance nine on S at every width in both runs.

An exploratory run motivated switching the decoder while holding PL fixed. The follow-up comparison of fixed PL plus CorrPM against static CorrPM had its own $27$-test family per run (S, H, J times three distances and three widths). Among H and J, $18/18$ cells in the first run and $17/18$ in the second improved significantly, or \textbf{35/36} across the two adjustments.

\lead{Expanded analysis}
Adding P and R and adjusting each adaptive decoder contrast jointly over both runs gives $2\times5\times3\times3=90$ tests. Under this correction the same H and J comparison gives \textbf{32/36} significant improvements. There were no significant gains over static CorrPM outside H and J. We form a separate family for each decoder pair. Static versus static comparisons enter once per distinct bank ($30$ tests), and contrasts restricted to the two switches have $36$ adaptive or $12$ static tests. There is no joint correction over a search across decoder pairs.

\begin{tabblock}{tab:paired}{\textbf{First update after the S-to-hotspot switch.}
At $d=9$ and $N=2{,}000$, both runs had $705$ static errors among $16{,}000$ tests (Wilson $95\%$ interval $[4.0990, 4.7354]\%$). Columns show fitted failures, their interval in percent, discordances, raw $p$ and the two adjustments of that same test.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}crcrrrr@{}}
\toprule
Run & PL & Wilson $95\%$ & $a/c$ & $p_{\rm pair}$ & Holm (27) & Holm (90)\\
\midrule
1 & 605 & [3.4966, 4.0881] & 126/226 & $1.088757\times10^{-7}$ & $1.7420\times10^{-6}$ & $7.730178\times10^{-6}$\\
2 & 644 & [3.7313, 4.3407] & 140/201 & 0.001126535 & 0.013518 & 0.06533904\\
\bottomrule
\end{tabular*}
\end{tabblock}

\noindent In the repeat, $61$ fewer failures pass the smaller adjustment but miss the larger one. This is a change in the testing family alone. The held-out predictions, sample size and discordances have not changed.

\lead{Timing boundary}
Fixed-support PL took $12$--$127$\,ms across the original grid on an Apple M1 Max. Timing starts with the Boolean window and includes packing, counting, shrinkage and optimization. Adding the correlated graph rebuild to the two fits in Table~\ref{tab:paired} gives $98.662$ and $100.969$\,ms. These are individual CPU wall times after observations arrive. They exclude one-time plan construction, shot acquisition and subsequent decoding. The pair estimator is faster but discards information from $X$ detectors.

\lead{Why a rate fit can stall}
For the first run at $d=9$ under S, $1{,}716$ true supports were absent from the nominal family. At $N=50{,}000$ the fitted and true log odds on shared supports of orders two through four had correlation $0.983$, yet mean absolute error rose from $0.064$ nominally to $0.207$ after fitting. A high correlation on the visible part of a model can conceal missing structure.

\clearpage
\section{Guarded Walsh--M\"obius support discovery}\label{sec:screen}
The PL fit cannot create a missing fault. To screen for one, we exploit the relation between measured log parity moments and the total intensity of all faults containing a set of detectors~\cite{blume,arms}.

\begin{lemma}[Superset intensity]\label{lem:walsh}
For a nonempty detector set $S$, under the independent XOR model of~\eqref{eq:moment},
\begin{equation}\label{eq:walsh}
 h(S)=2^{-|S|}\sum_{A\subseteq S}(-1)^{|A|}\log m_A
 =\sum_{F\supseteq S}q_F .
\end{equation}
\end{lemma}
\begin{proof}
Substitute $\log m_A=\sum_F q_F[(-1)^{|A\cap F|}-1]$. The constant term cancels since $S\ne\varnothing$. For each $F$, the remaining coefficient is $2^{-|S|}\sum_{A\subseteq S}(-1)^{|A\setminus F|}$. It is one if $S\subseteq F$. Otherwise toggling any fixed element of $S\setminus F$ pairs terms with opposite signs.
\end{proof}

\noindent A positive pair statistic can thus arise entirely from a four-detector event. We subtract the fitted nominal superset sum from $\widehat h(S)$, screen orders four down to one and subtract each retained larger set's estimated intensity from every strict candidate subset. We use the mean residual of time translates for this subtraction. This is a truncated, noisy inversion, not exact recovery of the support family.

\lead{Candidate sets}
The detector-only search (D) enumerates local pairs, triples and quadruples. Every pair must lie within four coordinate units on each axis in the same round or two in adjacent rounds. We require at most two $Z$ endpoints for decoding and assign frames by minimum-weight nominal paths. The geometry search (F) instead propagates all nine nonidentity Pauli products on neighboring data pairs at each ancilla readout through nominal Clifford detecting regions. It XORs detector and logical signatures, rejects ambiguous frames, merges duplicates and removes nominal supports. At $d=9$, F tests $7{,}318$ candidates against $173{,}697$ for D. This restriction assumes a location class and timing, without knowledge of which couplers are active.

\lead{Screen}
Differentiating the empirical log moments gives the centered influence at local pattern $x$,
\[
 \psi_S(x)=2^{-|S|}\sum_{A\subseteq S}
    \frac{(-1)^{|A|}\chi_A(x)}{m_A}.
\]
The derivative's constant term vanishes by the same cancellation as in Lemma~\ref{lem:walsh}. Use the empirical mean square $v_S$ of the plug-in influence and discard groups with any empirical moment at or below $0.02$. For residuals $R_S$ after superset subtraction, retain a group $g$ when
\[
 \sum_{S\in g}R_S > 4\sqrt{N^{-1}\sum_{S\in g}v_S+(2/N)^2}.
\]
This heuristic ignores covariance across translates and uncertainty from fitting, selection and multiple searches. It gives no formal false discovery guarantee.

\lead{Guard and joint refit}
A separate rate-only control at $1.5$ times the base noise prompted an additional rule (K). Keep an F hit only if no nominal support contains it. Equation~\eqref{eq:walsh} then forces $h(S)=0$ under any rate-only change on nominal independent supports. The guard sacrifices sensitivity to subsets, including singletons. Initialize each addition at intensity $0.0003$ and jointly refit~\eqref{eq:pl} on the enlarged family using the same window and regularization. One added event retains its correlated graph components and frame. With no additions we reuse the entire fixed fit. K replays only the scored windows because the fit has no cross-window state.

\clearpage
\subsection{Finding a support and using it in a decoder}
\begin{tabblock}{tab:recovery}{\textbf{Support recovery at $N=50{,}000$.}
Each run and distance contributes its own support instances. Hidden counts include all extra canonical signatures. Entries give true positives divided by selected counts. Precision and recall refer to K. A dash denotes an undefined ratio.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr rrr@{}}
\toprule
Case & Hidden & Detector D & Geometry F & Guarded K & Precision & Recall\\
\midrule
S & 5,388 & 3,512/3,576 & 3,518/3,528 & 3,518/3,528 & 99.72\% & 65.29\%\\
P & 768 & 448/462 & 448/448 & 448/448 & 100\% & 58.33\%\\
R & 5,388 & 3,467/3,538 & 3,467/3,495 & 3,467/3,495 & 99.20\% & 64.35\%\\
H + J & 0 & 0/637 & 0/126 & 0/0 & --- & ---\\
\bottomrule
\end{tabular*}
\end{tabblock}

\noindent Across all widths there were zero frame errors among true positives for D, F and K. This tests the assigned frames against the simulator after fitting. The measured syndromes alone do not identify a unique physical cause. In S, K recovered just $16$ true supports at $N=2{,}000$ and $484$ at $N=10{,}000$. At $N=50{,}000$ it recovered $3{,}518$, including $1{,}264$ and $1{,}256$ at $d=9$ with no false positives there. The two full guarded updates at this distance took $410.655$ and $413.254$\,ms, including the fixed fit, screening, extension, refit and decoder setup.

The rate-only check used separate banks seeded by $560300+d$. At $d=9$, raising all base rates by half led F to propose $150$ additions at each of the two smaller widths even though no support was missing. K retained none at either width or at $50{,}000$ shots. This control motivated K, so the replay evaluates a follow-up rule on the original banks rather than an independently selected model.

The guard made \textbf{zero additions in all 36 H and J cells}, across every distance, run and width. Its predictions matched fixed PL shot for shot. Unguarded geometry still added $126$ spurious supports at the largest width, and D made significantly more logical errors than fixed PL in $16$ of the $90$ cells overall.

\begin{tabblock}{tab:decode}{\textbf{Logical failures at $N=50{,}000$ on $96{,}000$ test shots per row.}
Static, fixed PL, D, F and K use CorrPM. The F + BP column changes only the decoder for the F fit. The final two columns use the exact hidden DEM with CorrPM and one-sweep BP plus Blossom. Lower counts are better.}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
Case & Static & Fixed PL & D & F & K & F + BP & Oracle CorrPM & Oracle BP\\
\midrule
S & 4,433 & 4,329 & 4,393 & 4,424 & 4,424 & 4,588 & 4,402 & 4,435\\
P & 3,247 & 3,117 & 3,127 & 3,120 & 3,120 & 3,492 & 3,121 & 3,475\\
H & 8,118 & 7,215 & 7,900 & 7,224 & 7,215 & 7,961 & 7,137 & 7,879\\
J & 8,092 & 7,141 & 7,451 & 7,146 & 7,141 & 7,994 & 7,079 & 7,929\\
R & 4,335 & 4,255 & 4,238 & 4,215 & 4,215 & 4,519 & 4,384 & 4,346\\
\bottomrule
\end{tabular*}
\end{tabblock}

\lead{Decoding}
F and K each produced \textbf{0/90} Holm-significant differences in either direction against fixed PL with CorrPM. With the same F rates, CorrPM beat BP plus Blossom in $47/90$ cells and lost in none. With augmented supports the pooled BP count on S fell from $4{,}777$ to $4{,}588$ failures. The corresponding H and J total rose from $15{,}851$ to $15{,}955$. These pooled counts do not constitute paired tests.

\lead{Oracle comparison}
On S the oracle CorrPM count was $4{,}402$ against $4{,}329$ for fixed PL. At $d=9$ alone the ordering reversed ($1{,}198$ against $1{,}278$). The oracle comparison is a separate family. Over all $90$ cells oracle CorrPM won four and fixed PL won twelve after Holm adjustment. The four oracle wins were on H or J. Neither the pooled reversal nor the absence of significant gains from screening establishes equivalence or a bound on achievable decoding accuracy.

\clearpage
\section{Discussion}\label{sec:discussion}
Figure~\ref{fig:contrast} holds the inference algorithm fixed. With rate drift on known supports, larger calibration windows recover most of the benefit of the true rates. When new faults appear, even the ordering of the true and fitted models depends on distance.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\sffamily\footnotesize]
\definecolor{warm}{HTML}{AC4B22}
\definecolor{sea}{HTML}{107773}
\node[anchor=west,font=\sffamily\small\bfseries,text=ink] at (0,150) {(a) Hotspot and switch};
\node[anchor=west,font=\sffamily\small\bfseries,text=ink] at (233,150) {(b) Uniform spectator faults};
\node[anchor=west] at (0,136) {Share of oracle gap closed by fixed PL};
\node[anchor=west] at (233,136) {Failures relative to fixed PL};
\foreach \x in {0,50,100}{
 \draw[black!16] (45+1.54*\x,24) -- +(0,94);
 \node[below] at (45+1.54*\x,24) {\x\%};
}
\foreach \y/\n/\v in {103/2/63.8,71/10/84.0,39/50/93.0}{
 \node[anchor=east] at (42,\y) {\n\,k};
 \fill[sea] (45,\y-7) rectangle (45+1.54*\v,\y+7);
 \node[anchor=east,text=white,font=\sffamily\footnotesize\bfseries] at (45+1.54*\v-1,\y) {\v\%};
}
\node at (123,-2) {Calibration shots};
\draw[black!20] (220,4)--(220,150);
\foreach \x in {-100,0,100,200}{
 \draw[black!16] (340+0.57*\x,24) -- +(0,94);
 \node[below] at (340+0.57*\x,24) {$\x$};
}
\draw[ink] (340,24)--(340,118);
\foreach \y/\d/\k/\o in {103/5/7/181,71/7/48/-28,39/9/40/-80}{
 \node[anchor=west] at (233,\y) {$d=\d$};
 \draw[sea,line width=1.5pt] (340,\y+5)--(340+0.57*\k,\y+5);
 \fill[sea] (340+0.57*\k,\y+5) circle (2.5pt);
 \node[anchor=west,text=sea] at (342+0.57*\k,\y+5) {$+\k$};
 \draw[warm,line width=1.5pt] (340,\y-5)--(340+0.57*\o,\y-5);
 \fill[warm] (340+0.57*\o-2.4,\y-7.4) rectangle +(4.8,4.8);
 \ifnum\o<0
 \node[anchor=east,text=warm] at (338+0.57*\o,\y-5) {$\o$};
 \else
 \node[anchor=west,text=warm] at (342+0.57*\o,\y-5) {$+\o$};
 \fi
}
\fill[sea] (280,-2) circle (2.5pt);
\node[anchor=west] at (284,-2) {Guarded};
\fill[warm] (352,-4.4) rectangle +(4.8,4.8);
\node[anchor=west] at (359,-2) {Oracle};
\end{tikzpicture}
\captionof{figure}{\textbf{Rate adaptation and the limits of support recovery.}
(a) For H and J, the denominator is the same $1{,}994$-failure difference between static and oracle CorrPM in all three rows.
(b) For S at $N=50{,}000$, each point subtracts the fixed PL count for the same $32{,}000$ tests at that distance. Negative values favor the indicated alternative. These are descriptive differences, pooled over runs.}
\label{fig:contrast}
\end{center}

\lead{Interpreting the plateau}
CorrPM uses a graph decomposition and a second matching pass. The one-sweep BP variant sees full fault supports before projecting approximate posterior probabilities onto edges. Neither computes the posterior mass of each logical class. An exact prior therefore need not minimize the error of either algorithm. Other fault constructions and noise regimes have shown benefits from DEM augmentation~\cite{augmentation}. Our experiment does not isolate the effects of decomposition, rate estimation and approximate inference from one another.

\lead{What the neural comparison establishes}
The stretched model conditions its correction on the full detector observation and improves on calibrated CorrPM in the biased CX experiment. Three BP iterations without a network are already competitive. The comparison supports using the combined decoder for difficult multi-body crosstalk. It does not attribute the entire gain to attention or establish that the same network would beat the oracle on the separate spectator streams.

\lead{Limits of the evidence}
The two random streams per condition quantify repeatability for the simulated circuit. Neither covers coherent faults, leakage, asynchronous changes or variation across devices. The geometry dictionary assumes readout-time Pauli bursts on neighboring data qubits. High precision within that dictionary can coexist with poor recall for faults at other locations or times. Neither the screening cutoff nor the guard guarantees a false positive rate on hardware.

\section{Conclusion}
For drift on known supports, the default supported by these experiments is fixed PL followed by correlated matching. For unexplained detector correlations, guarded screening offers a label-free diagnostic of candidate faults. When a calibrated graph still leaves substantial error under biased crosstalk, the stretched neural prior with BP and matching reduced failures on unseen geometries. The Boolean filter can spare neural work on sparse shots, subject to measured collision rates and the cost of escalation.

\clearpage
\appendix
\section{Synthetic controls for scale transfer}\label{sec:synthetic}
The synthetic experiments precede the circuit benchmarks. Both logical bits are scored, so an error in either counts as a failure. A uniform guess has $75\%$ error. The synthetic channels draw independent events at each location and combine them by XOR. Their factorized matching graphs are approximate descriptions of the channels. Absolute rates cannot be compared with the single-observable circuit results.

\subsection{Single-round Pauli model}
Per-qubit $(X,Y,Z)$ rates are $p(0.12,0.52,0.12)$. Each nearest-neighbor data bond fires at $0.22p$ with conditional weights $(0.36,0.24,0.24,0.08,0.08)$ for $(YY,XZ,ZX,XX,ZZ)$. We train at $p=0.048$ and test at $p=0.045$. The $270{,}650$-parameter model trains on $d=3,5$ in $7.87$\,s on a T4. A $d=9$ validation set enters checkpoint selection. Zero-shot here means zero gradient updates at the target size, a weaker protocol than in Section~\ref{sec:stim}.

\plot{fig1_2d_3d_stretch_and_anbias.pdf}{fig:stretch}{\textbf{Synthetic transfer.}
(a) Single-round and (b) repeated-measurement joint logical error. Stars mark training sizes.
(c) Boundary attention with and without the multiplicity correction (labeled \texttt{an\_bias}). The inset shows temporal boundary mass at distance five.}

\begin{tabblock}{tab:2d}{\textbf{Single-round joint error.}
Each distance uses $20{,}000$ shots except $d=17$ ($15{,}000$). UF denotes unweighted Union-Find. Local uses a $5\times5$ window. Warm reports the better tested target budget where available.}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccccccc@{}}
\toprule
$d$ & MWPM & UF & Bilin. & Local & No bias & Corrected & \textbf{Warm} \\
\midrule
$3^*$ & 8.115\% & 8.190\% & 5.425\% & 5.425\% & 5.425\% & 5.425\% & --- \\
$5^*$ & 5.975\% & 6.455\% & 3.810\% & 3.810\% & 3.810\% & 3.810\% & --- \\
$7$ & 4.710\% & 5.320\% & 3.545\% & \textbf{3.205\%} & 3.405\% & 3.360\% & --- \\
$9$ & 3.690\% & 4.420\% & 2.585\% & \textbf{2.305\%} & 2.445\% & 2.400\% & \textbf{1.890\%} \\
$11$ & 2.755\% & 3.495\% & 1.920\% & 1.685\% & \textbf{1.680\%} & 1.780\% & \textbf{1.475\%} \\
$13$ & 2.140\% & 2.670\% & 1.495\% & \textbf{1.160\%} & 1.280\% & 1.205\% & \textbf{1.030\%} \\
$17$ & 1.193\% & 1.593\% & 0.927\% & \textbf{0.693\%} & 0.880\% & 0.800\% & \textbf{0.607\%} \\
\bottomrule
\end{tabular*}
\end{tabblock}

\noindent The matching baseline uses degree-dependent marginal parity probabilities. Neural predictions above $0.50$ are peeled before greedy pairing, exact matching for up to eight remaining defects and a boundary heuristic that omits defects beyond the top sixteen. Global-query boundary mass on the first $64$ shots fell from $81.6\%$ to $29.5\%$ without correction and stayed within $77.4$--$81.6\%$ with it. Local attention gave the lowest zero-update error at four of five larger distances. Warm tuning took $1.11$--$2.22$\,s. At equal nominal cost, cold training beat zero-shot global correction at $d=9$ and $11$.

\clearpage
\subsection{Repeated measurements and negative controls}
In each round the per-qubit $(X,Y,Z)$ rates are $p(0.15,0.70,0.15)$. Each bond fires at $0.25p$ with weights $(0.36,0.20,0.20,0.12,0.12)$ in the preceding order. Before the final round each check independently incurs a $0.20p$ joint $Y$ hook on its first incident qubit and its own measurement, plus a possible $0.80p$ measurement flip. Initial and final measurement noise is zero. With data errors $e_t$ and measurement flips $m_t$, the detectors obey $D^Z_t=H_Z e^X_t\oplus m^Z_t\oplus m^Z_{t-1}$ and its dual.

The $410{,}375$-parameter network trained at $p=0.025$ on $(3,3)$ and $(5,5)$ for $500$ updates of batch size $128$ in $15.9$\,s on an L4. Both synthetic networks use four width-$64$ blocks with four heads, depthwise convolutions and four experts with single-expert routing. The 3D model uses peeling thresholds $0.55/0.60$ selected on $4{,}000$ validation shots at $(5,5)$. Residual matching uses the baseline graph with spatial, temporal and diagonal rates $p(1.19,0.80,0.20)$.

\begin{tabblock}{tab:3d}{\textbf{Repeated-measurement joint error.}
Each geometry uses $6{,}000$--$12{,}000$ trials. S/T gives spatial and temporal boundary mass in percent across all last-block queries, including padding, on the first $64$--$128$ shots. Gain divides MWPM error by the fully corrected rate.}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccccc@{}}
\toprule
$(d,T)$ & MWPM & Trilin. & No bias (S/T) & Spatial & Full (S/T) & Gain \\
\midrule
$(3,3)^*$ & 19.87\% & \textbf{13.93\%} & 14.07\% (100/63) & 14.07\% & 14.07\% (100/63) & $1.41\times$ \\
$(5,5)^*$ & 28.39\% & 18.55\% & 18.55\% (81/37) & 18.55\% & 18.55\% (81/37) & $1.53\times$ \\
$(7,7)$ & 36.33\% & 23.67\% & \textbf{23.62\%} (65/27) & 23.82\% & 23.93\% (78/37) & $1.52\times$ \\
$(9,9)$ & 42.19\% & \textbf{27.03\%} & 27.05\% (53/21) & 27.05\% & 27.19\% (76/36) & $1.55\times$ \\
$(11,11)$ & 48.57\% & 31.62\% & 31.67\% (45/17) & \textbf{31.42\%} & \textbf{31.42\%} (76/35) & $1.55\times$ \\
$(5,15)$ & 57.93\% & 45.94\% & 45.79\% (83/13) & 45.79\% & \textbf{45.50\%} (83/35) & $1.27\times$ \\
$(5,25)$ & 69.27\% & \textbf{60.17\%} & 60.20\% (82/7.6) & 60.20\% & 60.35\% (82/33) & $1.15\times$ \\
\bottomrule
\end{tabular*}
\end{tabblock}

\plot{fig2_3d_flop_mult_and_lop3_latency.pdf}{fig:lop3}{\textbf{Compute comparisons on synthetic channels.}
(a) At $(9,9)$, zero-shot transfer yielded $2{,}175$ failures among $8{,}000$ shots against $2{,}197$ at $1.99\times$ native compute. This is a single-seed comparison. A further $7.26$\,s of training gave $25.25\%$ error.
(b) Prepacked single-shot filter times on T4 (2D) and L4 (3D). Labels give acceptance at $p=0.001$.}

\noindent Under independent $X$ and $Z$ flips, factorized matching was better. At $d=9$, matching and the network gave respectively $3.19\%$ and $7.07\%$ in 2D at $p=0.055$, and $8.80\%$ and $18.60\%$ for the 400-step 3D control at $p=0.025$. Changing the 2D test distribution to depolarizing noise at $p=0.090$ also favored matching ($4.39\%$ versus $5.89\%$ at $d=9$).

\clearpage
\section{Filter timing and validation}\label{sec:timing}
The synthetic implementation uses bit-sliced isolation clauses. A CPU replay of $337{,}000$ shots accepted $294{,}624$. Three accepted predictions had incorrect logical labels, all at $p=0.003$ and $d=5$. One occurred in 2D and two in 3D. The observed hybrid and full-decoder error rates agreed on every split despite these errors. This illustrates the distinction between coverage and correctness in Lemma~\ref{lem:coverage}.

\begin{tabblock}{tab:lop3}{\textbf{Prepacked synthetic kernels.}
Times are per shot. Acceptance is measured at $p=0.001$. The estimated speed ratio at batch size $256$ is $t_n/(t_f+P(\mathrm{escalation})t_n)$ for filter and network times $t_f,t_n$. It excludes host packing, transfers and CPU matching.}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccccc@{}}
\toprule
Geom. & Groups & Plan & $B{=}1$ & $B{=}256$ & Acc.\% & Est.\ ratio \\
\midrule
2D $d{=}5$ (\texttt{T4}) & 3 & 0.8\,KiB & 3.67\,$\mu$s & 0.015\,$\mu$s & 99.4\% & $149.0\times$ \\
2D $d{=}9$ (\texttt{T4}) & 16 & 4.2\,KiB & 6.90\,$\mu$s & 0.026\,$\mu$s & 98.1\% & $52.9\times$ \\
2D $d{=}13$ (\texttt{T4}) & 39 & 10.3\,KiB & 4.40\,$\mu$s & 0.023\,$\mu$s & 96.0\% & $24.6\times$ \\
2D $d{=}17$ (\texttt{T4}) & 69 & 18.2\,KiB & 5.84\,$\mu$s & 0.032\,$\mu$s & 93.3\% & $14.8\times$ \\
\midrule
3D $(5,5)$ (\texttt{L4}) & 61 & 18.0\,KiB & 4.39\,$\mu$s & 0.019\,$\mu$s & 95.9\% & $24.3\times$ \\
3D $(7,7)$ (\texttt{L4}) & 266 & 78.5\,KiB & 4.22\,$\mu$s & 0.031\,$\mu$s & 87.1\% & $7.7\times$ \\
3D $(9,9)$ (\texttt{L4}) & 691 & 203.8\,KiB & 4.50\,$\mu$s & 0.058\,$\mu$s & 73.3\% & $3.7\times$ \\
\bottomrule
\end{tabular*}
\end{tabblock}

\begin{tabblock}{tab:stream}{\textbf{Original T4 timing stream before the closure replay.}
All latencies are microseconds per shot. Streamed pairs give median/99th percentile. The hybrid includes packing, host transfers, the gate and any neural and matching escalation. Raw gives median kernel time for batches of one and 64. E denotes equal-rate depolarization and X denotes crosstalk.}
\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccrrrr@{}}
\toprule
 & $d=T$ & $10^3p$ & Raw (1/64) & Hybrid (1) & Hybrid (64) & CPU CorrPM (1)\\
\midrule
E & 5 & 1 & 4.82/0.072 & 355.2/20,144 & 325.0/536.4 & 7.47/19.95\\
E & 5 & 3 & 9.12/0.187 & 398.5/43,970 & 328.7/753.7 & 12.06/35.60\\
E & 7 & 1 & 9.39/0.239 & 269.9/24,223 & 352.3/535.3 & 18.98/51.27\\
E & 7 & 3 & 8.91/0.293 & 20,819/51,231 & 622.7/1,037 & 24.51/63.90\\
E & 9 & 1 & 10.70/0.398 & 409.4/48,455 & 568.0/920.8 & 20.36/56.68\\
E & 9 & 3 & 10.86/0.543 & 24,626/57,364 & 2,051/2,327 & 53.06/131.6\\
\addlinespace
X & 7 & 1 & 8.82/0.160 & 312.2/47,730 & 420.4/614.5 & 13.43/45.59\\
X & 9 & 1 & 9.10/0.237 & 23,416/54,918 & 1,416/1,732 & 22.84/60.76\\
\bottomrule
\end{tabular*}
\end{tabblock}

\noindent The initial stream used $4{,}000$ single shots and $16{,}000$ batched shots per E row, and $2{,}000$ and $9{,}600$ per X row. One single shot at E, $d=5$, $p=0.003$, and one at X, $d=7$, $p=0.001$, were incorrectly accepted. Each of these configurations also had four wrong accepts in the batched stream. Table~\ref{tab:filter} reports the separate single-shot replay after correcting the exclusion rules. Kernel agreement with CPU evaluation, checked on $1{,}024$ inputs per configuration, tests bit-level execution only.

At batch size $16$ and $p=0.001$, the median hybrid time for E fell to $31.3\,\mu$s per shot at $d=5$, where $68.4\%$ of batches avoided escalation entirely. At $d=7$ and $9$ it rose to $1.41$ and $1.57$\,ms per shot. Even a high per-shot acceptance rate can leave most batches with at least one expensive call.

\clearpage
\section{Reproducibility and statistical checks}
The drift measurements used an Apple M1 Max, Python 3.12.7, NumPy 2.2.6 and SciPy 1.14.1 with single-threaded numerical libraries and three native workers for BP batches. The guarded replay used one worker. Stim streams can depend on the software version, vector instructions and batch size. We compare models on shared detector matrices within each test and count failures per memory experiment.

For the neural benchmarks, let $b=\lfloor 10^5 p\rfloor$ as evaluated in floating-point arithmetic. The DEM training banks at $d=3,5$ use seeds $11000+b$ and $12000+b$, validation uses $13000+b$, and the circuit test bank uses $200000+b+100d+T$. The native models add $100$ to the three training seeds. Their paired test compares predictions on the same memory shots, whereas the quoted standard deviations describe variation across trained models.

For the pair baseline we used the projected intensity $(\log m_{\{i,j\}}-\log m_{\{i\}}-\log m_{\{j\}})/4$ and subtracted incident pair intensities from $-\tfrac12\log m_{\{i\}}$ for a boundary edge. We pooled time translates with the same nominal prior, used $2{,}000$ nominal pseudo-shots, floored empirical moments at $10^{-9}$ and clipped multipliers to the PL bounds. This recovers the nominal pair graph at population moments, but cannot distinguish mechanisms with the same $Z$ projection using $X$ information.

The numerical checks compare local marginals with direct convolution, analytic derivatives with finite differences, and BP messages with cavity products. They check the detector-only input shape, the order of fitting and scoring, both switch directions, cancellation across decomposed components and reconstruction of correlated DEMs. The statistical checks use paired discordances and unrounded binomial tails for the Holm decisions. Pooled counts across distinct test sets summarize the magnitude of effects. They do not supply extra independent replications of the calibration process.

\end{document}